\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Exact Unimodularity, Adjacency, and Continued-Fraction Depth Identities in the Stern--Brocot Tree}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a complete, self-contained, and Lean~4.37.1 machine-verified formalization of the Stern--Brocot tree modeled via the free monoid generated by the two unimodular matrices
\[
L = \begin{pmatrix} 1 & 0 \\ 1 & 1 \end{pmatrix}, \qquad
R = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}
\]
in $\mathrm{SL}(2, \mathbb{N})$. For every finite path $p \in \{L, R\}^*$ with matrix product $M(p) = \begin{pmatrix} a & b \\ c & d \end{pmatrix}$, we prove: (1) exact unimodularity $ad = bc + 1$ (equivalently $\det M(p) = 1$); (2) exact mediant evaluation $(a+b)/(c+d)$ from the left and right boundary columns $(b, d)$ and $(a, c)$, which satisfy the exact Farey adjacency identity $ad - bc = 1$; (3) exact strict ordering of every node and every left/right subtree relative to its boundary interval; (4) exact irreducibility $\gcd(a+b, c+d) = 1$ (proved both inductively and directly from unimodularity); (5) exact completeness and uniqueness---every reduced positive rational $u/v$ with $u, v > 0$ and $\gcd(u, v) = 1$ occurs at a unique path $p$, constructively recovered by the subtractive Euclidean algorithm; (6) exact reciprocal symmetry under direction flipping; and (7) exact run-length and continued-fraction depth and matrix-product identities, showing that a continued fraction $[a_0; a_1, \dots, a_k]$ with $a_k \ge 1$ corresponds to a path of exact depth $\left(\sum_{i=0}^k a_i\right) - 1$. All definitions and theorems are verified from first principles in Lean~4.37.1 with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The Stern--Brocot tree, introduced independently by M.~A.~Stern~\cite{stern1858} and A.~Brocot~\cite{brocot1861} and popularized in algorithmic combinatorics by Graham, Knuth, and Patashnik~\cite{gkp1994}, organizes all positive rational numbers in lowest terms as an infinite binary tree generated by repeated mediants. Starting from the sentinel pair $(0/1, 1/0)$, each node inserts the mediant $(b+a)/(d+c)$ between its left boundary $b/d$ and right boundary $a/c$, and recursively branches into the left sub-interval $(b/d,\, (b+a)/(d+c))$ and right sub-interval $((b+a)/(d+c),\, a/c)$.

A classical matrix encoding replaces the interval endpoints by the columns of a $2 \times 2$ matrix in $\mathrm{SL}(2, \mathbb{N})$. Using the generators
\[
L = \begin{pmatrix} 1 & 0 \\ 1 & 1 \end{pmatrix}, \qquad
R = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix},
\]
each finite path $p = (d_1, \dots, d_m) \in \{L, R\}^*$ evaluates to the matrix product
\[
M(p) = d_1 d_2 \cdots d_m = \begin{pmatrix} a & b \\ c & d \end{pmatrix}
\]
with $M([]) = I = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}$. Under this convention, the left boundary fraction is $b/d$ (second column, initialized at $0/1$), the right boundary fraction is $a/c$ (first column, initialized at $1/0$), and the fraction stored at $p$ is the mediant
\[
\operatorname{frac}(M(p)) = M(p)\begin{pmatrix} 1 \\ 1 \end{pmatrix} = \begin{pmatrix} a + b \\ c + d \end{pmatrix}.
\]

The purpose of this paper is to provide a fully self-contained, subtraction-free, first-principles formalization of all core algebraic, order-theoretic, number-theoretic, and continued-fraction properties of the Stern--Brocot tree in Lean~4.37.1, without Mathlib or any external dependencies.

\section{Matrix Monoid and Unimodularity}

We represent a $2 \times 2$ matrix over $\mathbb{N}$ by the record
\[
\operatorname{Mat2} = \{(a, b, c, d) \in \mathbb{N}^4\} \longleftrightarrow \begin{pmatrix} a & b \\ c & d \end{pmatrix},
\]
equipped with standard matrix multiplication, column-vector action $\operatorname{act}(M, (x, y)) = (ax + by,\, cx + dy)$, and the row-and-column flip involution
\[
\operatorname{flipMat}\begin{pmatrix} a & b \\ c & d \end{pmatrix} = \begin{pmatrix} d & c \\ b & a \end{pmatrix}.
\]
To avoid saturating subtraction over $\mathbb{N}$, unimodularity is expressed additively as
\[
\operatorname{Unimodular}(M) \iff a d = b c + 1,
\]
which we prove equivalent to the integer determinant condition $\det_{\mathbb{Z}}(M) = ad - bc = 1$ (\texttt{detInt\_eq\_one\_iff}).

\begin{theorem}[Unimodularity and Adjacency]\label{thm:unimodular}
For every path $p \in \{L, R\}^*$:
\begin{enumerate}
\item $M(p)$ is unimodular: $a d = b c + 1$, equivalently $\det_{\mathbb{Z}}(M(p)) = 1$.
\item The left boundary $(b, d)$ and right boundary $(a, c)$ satisfy the exact adjacency identity $a d = b c + 1$.
\item The node fraction is the exact mediant of the left and right boundaries:
\[
\operatorname{frac}(M(p)) = (b + a,\; d + c).
\]
\end{enumerate}
\end{theorem}

Right-multiplying by a single generator updates the interval boundaries as expected:
\begin{align*}
\operatorname{leftCol}(M(p \mathbin{+\!\!+} [L])) &= \operatorname{leftCol}(M(p)), &
\operatorname{rightCol}(M(p \mathbin{+\!\!+} [L])) &= \operatorname{nodeFrac}(p), \\
\operatorname{leftCol}(M(p \mathbin{+\!\!+} [R])) &= \operatorname{nodeFrac}(p), &
\operatorname{rightCol}(M(p \mathbin{+\!\!+} [R])) &= \operatorname{rightCol}(M(p)).
\end{align*}
Moreover, the involution $\operatorname{flipMat}$ is a monoid homomorphism swapping $L$ and $R$ (\texttt{flipMat\_mul}, \texttt{flipMat\_L}, \texttt{flipMat\_R}), yielding exact reciprocal symmetry: if $\operatorname{flipPath}(p)$ replaces each $L$ by $R$ and each $R$ by $L$, then
\[
\operatorname{nodeFrac}(\operatorname{flipPath}(p)) = (\operatorname{nodeFrac}(p)_2,\; \operatorname{nodeFrac}(p)_1).
\]

\section{Strict Ordering and Subtree Separation}

We define division-free rational strict inequality on $\mathbb{N} \times \mathbb{N}$ by
\[
(u_1, u_2) \prec (v_1, v_2) \iff u_1 v_2 < v_1 u_2.
\]
Note that this handles the sentinel $1/0$ cleanly: $(u_1, u_2) \prec (1, 0)$ holds iff $0 < u_2$, and $(0, 1) \prec (u_1, u_2)$ holds iff $0 < u_1$.

\begin{lemma}[Interior Positivity]\label{lem:act-strict}
Let $M$ be unimodular and let $u, v \in \mathbb{N}$ satisfy $u > 0$ and $v > 0$. Then
\[
\operatorname{leftCol}(M) \prec \operatorname{act}(M, (u, v)) \prec \operatorname{rightCol}(M).
\]
\end{lemma}

\begin{proof}
Since $bc < ad$, multiplying by $u > 0$ and $v > 0$ gives $u(bc) < u(ad)$ and $v(bc) < v(ad)$. Expanding the cross products yields
\begin{align*}
b(cu + dv) &= u(bc) + bdv < u(ad) + bdv = (au + bv)d, \\
(au + bv)c &= acu + v(bc) < acu + v(ad) = a(cu + dv). \qedhere
\end{align*}
\end{proof}

\begin{theorem}[Strict Ordering and Subtree Separation]\label{thm:ordering}
For all paths $p, q \in \{L, R\}^*$:
\begin{enumerate}
\item Both components of $\operatorname{nodeFrac}(p)$ are strictly positive.
\item $\operatorname{leftCol}(M(p)) \prec \operatorname{nodeFrac}(p) \prec \operatorname{rightCol}(M(p))$.
\item $\operatorname{leftCol}(M(p)) \prec \operatorname{nodeFrac}(p \mathbin{+\!\!+} (L :: q)) \prec \operatorname{nodeFrac}(p)$.
\item $\operatorname{nodeFrac}(p) \prec \operatorname{nodeFrac}(p \mathbin{+\!\!+} (R :: q)) \prec \operatorname{rightCol}(M(p))$.
\end{enumerate}
\end{theorem}

In particular, setting $p = []$ shows that every path beginning with $L$ represents a fraction strictly less than $1/1$, and every path beginning with $R$ represents a fraction strictly greater than $1/1$.

\section{Irreducibility, Completeness, and Uniqueness}

\begin{theorem}[Exact Irreducibility]\label{thm:coprime}
For every path $p \in \{L, R\}^*$, the fraction $\operatorname{nodeFrac}(p) = (u, v)$ satisfies $\gcd(u, v) = 1$.
\end{theorem}

We formalize two independent proofs: an inductive proof (\texttt{nodeFrac\_coprime}) using $\gcd(u, u+v) = \gcd(u+v, v) = \gcd(u, v)$ starting from $\gcd(1, 1) = 1$, and a direct B\'ezout-style proof from unimodularity (\texttt{unimodular\_frac\_coprime}): writing $(a+b)d = b(c+d) + 1$, any common divisor $g$ of $a+b$ and $c+d$ divides $1$, so $g = 1$.

To establish completeness, we define the terminating subtractive Euclidean function
\[
\operatorname{pathTo}(u, v) = \begin{cases}
[] & \text{if } u = 0 \lor v = 0 \lor u = v, \\
L :: \operatorname{pathTo}(u, v - u) & \text{if } 0 < u < v, \\
R :: \operatorname{pathTo}(u - v, v) & \text{if } 0 < v < u.
\end{cases}
\]

\begin{theorem}[Exact Bijection]\label{thm:bijection}
\begin{enumerate}
\item \emph{Completeness} (\texttt{nodeFrac\_pathTo}): If $u, v > 0$ and $\gcd(u, v) = 1$, then $\operatorname{nodeFrac}(\operatorname{pathTo}(u, v)) = (u, v)$.
\item \emph{Cross-product injectivity} (\texttt{evalPath\_ratio\_inj}): For any paths $p, q \in \{L, R\}^*$, if $\operatorname{nodeFrac}(p)_1 \operatorname{nodeFrac}(q)_2 = \operatorname{nodeFrac}(q)_1 \operatorname{nodeFrac}(p)_2$, then $p = q$.
\item \emph{Unique existence} (\texttt{existsUnique\_path}): Every reduced positive rational $(u, v)$ appears at a unique path $p \in \{L, R\}^*$.
\item \emph{Left inverse} (\texttt{pathTo\_nodeFrac}): For every path $p \in \{L, R\}^*$, $\operatorname{pathTo}(\operatorname{nodeFrac}(p)) = p$.
\end{enumerate}
\end{theorem}

The proof of cross-product injectivity proceeds by structural recursion on $p$ and $q$: the root-separation corollaries eliminate all mismatched pairs $([], L::q')$, $([], R::q')$, $(L::p', R::q')$, and symmetric cases, while for matching leading steps $L$ or $R$ the linear cross-product cancels directly to the inductive hypothesis.

\section{Continued-Fraction Depth and Matrix Product Identities}

Let $\operatorname{powL}(k) = \begin{pmatrix} 1 & 0 \\ k & 1 \end{pmatrix} = L^k$ and $\operatorname{powR}(k) = \begin{pmatrix} 1 & k \\ 0 & 1 \end{pmatrix} = R^k$, and define $\operatorname{stepMat}(L, k) = \operatorname{powL}(k)$ and $\operatorname{stepMat}(R, k) = \operatorname{powR}(k)$.

For any path $p$, its run-length encoding $\operatorname{rle}(p)$ merges consecutive equal directions into pairs $(d, k)$. We prove both
\[
\operatorname{rleSum}(\operatorname{rle}(p)) = |p| \qquad \text{and} \qquad \operatorname{evalRLE}(\operatorname{rle}(p)) = M(p).
\]

For a simple continued fraction $c = [a_0; a_1, \dots, a_k]$, we define its numerator/denominator evaluator inductively by $\operatorname{evalCF}([a]) = (a, 1)$ and $\operatorname{evalCF}(a :: r) = (a p + q, p)$ where $(p, q) = \operatorname{evalCF}(r)$. We convert $c$ into an alternating Stern--Brocot path $\operatorname{cfToPath}(c)$ starting with direction $R$ (so $a_0$ copies of $R$, then $a_1$ copies of $L$, and so on, with $a_k - 1$ copies in the final run), and define the corresponding alternating matrix product $\operatorname{evalCFMat}(c)$.

\begin{theorem}[Continued-Fraction Matrix Product and Depth Identities]\label{thm:cf}
Let $c = [a_0; a_1, \dots, a_k]$ be a non-empty list of natural numbers with $a_k \ge 1$. Then:
\begin{enumerate}
\item $M(\operatorname{cfToPath}(c)) = \operatorname{evalCFMat}(c)$ (\texttt{evalPath\_cfToPath}).
\item $\operatorname{nodeFrac}(\operatorname{cfToPath}(c)) = \operatorname{evalCF}(c)$ (\texttt{nodeFrac\_cfToPath}).
\item $|\operatorname{cfToPath}(c)| = \left(\sum_{i=0}^k a_i\right) - 1$ (\texttt{cfToPath\_length}).
\end{enumerate}
Conversely, extracting the continued fraction $\operatorname{pathToCF}(p)$ from any path $p \in \{L, R\}^*$ (prepending $a_0 = 0$ if $p$ begins with $L$, and incrementing the final run by $1$) satisfies
\[
\sum_{a \in \operatorname{pathToCF}(p)} a = |p| + 1 \qquad (\text{\texttt{listSum\_pathToCF}}).
\]
\end{theorem}

The depth shift of $-1$ reflects the convention that the root $1/1 = [1]$ sits at depth $0$ with path $[]$, while its continued fraction has partial-quotient sum $1$.

\section{Worked Examples}

The following examples are verified directly inside Lean~4.37.1 via kernel \texttt{\#eval}:

\begin{table}[h]
\centering
\begin{tabular}{@{}llllll@{}}
\toprule
Fraction & Path $p$ & Depth $|p|$ & $\operatorname{pathToCF}(p)$ & $\sum a_i - 1$ & $M(p)$ \\
\midrule
$1/1$ & $[]$ & $0$ & $[1]$ & $0$ & $\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}$ \\
$3/5$ & $[L, R, L]$ & $3$ & $[0, 1, 1, 2]$ & $3$ & $\begin{pmatrix} 2 & 1 \\ 3 & 2 \end{pmatrix}$ \\
$7/5$ & $[R, L, L, R]$ & $4$ & $[1, 2, 2]$ & $4$ & $\begin{pmatrix} 3 & 4 \\ 2 & 3 \end{pmatrix}$ \\
$5/7$ & $[L, R, R, L]$ & $4$ & $[0, 1, 2, 2]$ & $4$ & $\begin{pmatrix} 3 & 2 \\ 4 & 3 \end{pmatrix}$ \\
$13/8$ & $[R, L, R, L, R]$ & $5$ & $[1, 1, 1, 1, 2]$ & $5$ & $\begin{pmatrix} 5 & 8 \\ 3 & 5 \end{pmatrix}$ \\
\bottomrule
\end{tabular}
\caption{Worked examples checked by kernel evaluation in \texttt{Paper17.lean}.}
\end{table}

For $7/5$, we have $\operatorname{evalPath}([R, L, L, R]) = \begin{pmatrix} 3 & 4 \\ 2 & 3 \end{pmatrix}$, whose determinant is $3 \cdot 3 - 4 \cdot 2 = 1$, whose boundaries are $4/3$ (left) and $3/2$ (right) satisfying $4/3 < 7/5 < 3/2$, whose flip $\operatorname{flipPath}([R, L, L, R]) = [L, R, R, L]$ yields $5/7$, and whose continued fraction $[1, 2, 2]$ satisfies $\operatorname{evalCF}([1, 2, 2]) = (7, 5)$ and $(1 + 2 + 2) - 1 = 4$.

\section{Formal Verification Summary}

All results are formalized in the standalone Lean~4.37.1 module \texttt{Paper17.lean} (namespace \texttt{HexagonPapers.Paper17}), packaged with \texttt{lean-toolchain}, \texttt{lakefile.toml}, and \texttt{LICENSE} under \texttt{anc/}. It builds via \texttt{lake build} with zero warnings, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Theorem Name & Axioms \\
\midrule
Unimodularity ($\mathbb{N}$) & \texttt{evalPath\_unimodular} & P, C, Q \\
Determinant ($\mathbb{Z}$) & \texttt{evalPath\_det\_eq\_one} & P, C, Q \\
Boundary adjacency & \texttt{evalPath\_adjacency} & P, C, Q \\
Mediant evaluation & \texttt{nodeFrac\_eq\_mediant} & P \\
Left step boundaries & \texttt{evalPath\_step\_L} & P \\
Right step boundaries & \texttt{evalPath\_step\_R} & P \\
Node strict ordering & \texttt{nodeFrac\_between\_boundaries} & P, C, Q \\
Left subtree separation & \texttt{left\_subtree\_strict\_order} & P, C, Q \\
Right subtree separation & \texttt{right\_subtree\_strict\_order} & P, C, Q \\
Coprimality (inductive) & \texttt{nodeFrac\_coprime} & P, C, Q \\
Coprimality (B\'ezout) & \texttt{unimodular\_frac\_coprime} & P, C, Q \\
Completeness & \texttt{nodeFrac\_pathTo} & P, C, Q \\
Cross-product injectivity & \texttt{evalPath\_ratio\_inj} & P, C, Q \\
Exact bijection & \texttt{existsUnique\_path} & P, C, Q \\
Left inverse & \texttt{pathTo\_nodeFrac} & P, C, Q \\
Reciprocal symmetry & \texttt{nodeFrac\_flipPath} & P, C, Q \\
RLE sum & \texttt{rleSum\_rle} & P, C, Q \\
RLE matrix product & \texttt{evalRLE\_rle} & P \\
CF matrix product & \texttt{evalPath\_cfToPath} & P, C \\
CF evaluation & \texttt{nodeFrac\_cfToPath} & P, C, Q \\
CF depth identity & \texttt{cfToPath\_length} & P, C, Q \\
Converse CF depth & \texttt{listSum\_pathToCF} & P, C, Q \\
\bottomrule
\end{tabular}
\caption{Audit of principal machine-verified theorems in \texttt{HexagonPapers.Paper17}. Axiom abbreviations: P = \texttt{propext}, C = \texttt{Classical.choice}, Q = \texttt{Quot.sound}.}
\end{table}

\end{document}